\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}
\newcommand{\no}{\not\leftrightarrow}
\title{Polynomial one-arm bounds for critical long-range\\ percolation at the borderline decay exponent}
\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove polynomial decay of the critical one-arm probability for symmetric independent long-range bond percolation on $\Z^d$, $d\ge2$, when the kernel tail $T$ satisfies $n^dT(n)=o(\log\log n)$. This includes the pure borderline law $J(x)\asymp \|x\|_\infty^{-2d}$ and gives an affirmative answer to Pei's Question 8.1. The bound implies a polynomial upper bound on the near-critical percolation probability and a quantitative bound on the truncated critical susceptibility.
\end{abstract}

\section{Statement}
Throughout, $\|\cdot\|$ denotes the maximum norm, $\Lambda_r(x)=\{y\in\Z^d:\|y-x\|\le r\}$, and $\Lambda_r=\Lambda_r(0)$. In the product bond model, the bond $\{x,y\}$ is open with probability $1-\exp[-\beta J(y-x)]$. Assume $J$ is nonnegative and summable off zero, invariant under signed coordinate permutations, and its support generates $\Z^d$. Set $T(r)=\sum_{\|z\|>r}J(z)$, $\theta(\beta)=\Pp_\beta(0\leftrightarrow\infty)$ and $\beta_c=\inf\{\beta:\theta(\beta)>0\}$. Positivity of $\beta_c$ follows by summing the weights of simple paths; finiteness follows by taking two linearly independent supported steps, whose plane contains an independent square-lattice bond model at density arbitrarily close to one. Write $\pi(r)$ for the probability, at $\beta_c$, of reaching distance at least $r$ from zero, and $\pi_w(r)$ for the same probability with bonds longer than $w$ suppressed, at the full model's $\beta_c$. Put $\pi(0)=1$, $\tau(x)=\Pp_{\beta_c}(0\leftrightarrow x)$ and $\chi(r)=\sum_{\|x\|\le r}\tau(x)$.
\begin{theorem}\label{thm}
Suppose $d\ge2$ and
\begin{equation}\label{tail}
 n^dT(n)=o(\log\log n).
\end{equation}
Then there exist $\alpha\in(0,1/4)$ and $C<\infty$ such that for integers $n\ge1$ and $0<h<1$,
\[
 \pi(n)\le C n^{-\alpha},\qquad
 \chi(n)\le C n^{d-2\alpha},\qquad
 \theta(\beta_c+h)\le C h^{\alpha/(d-\alpha)}.
\]
\end{theorem}
Under the assumptions of Pei's Question 8.1 \cite[\S8]{Pei}, the tail is $O(n^{-d})$, and the theorem proves critical extinction. Pei's Question 8.3 asks for a near-critical power bound under the assumptions of his Theorem 1.1, including $J(e_1)>0$ and $\liminf_n n^dT(n)=0$. Our theorem proves its conclusion on the intersection of those assumptions with \eqref{tail}, not for arbitrary intermittent tails. No critical continuity result, strict truncation result, or pointwise decay assumption on $J$ is used.

\section{Finite comparison and concentration}\label{sec:comparison}
We use a pathwise form of Feng's finite-graph comparison \cite[\S2, Proposition 1 and proof of Theorem 2]{Feng}. On a finite independent bond graph, fix a source $o$, a set $A$ not containing it, and a target $U$. One can sample an open simple path $\Gamma$ on $o\leftrightarrow A$, stopped at its first contact with $A$, such that for every deterministic class $\mathcal G$ of such paths,
\begin{equation}\label{pathcmp}
 \Pp(o\leftrightarrow A,\ o\no U)
 \le \Pp(o\leftrightarrow A,\ \Gamma\notin\mathcal G)
 + \sup_{\gamma\in\mathcal G}\Pp(\gamma\no U)^{1/3}.
\end{equation}
The path in the last probability denotes its deterministic vertex set, and the empty supremum is zero. Feng gives the cube-root estimate conditional on each value of the lifted random path on a graph of degree at most three with degree-one terminals. A vertex in the original graph is replaced by a path of deterministic bonds with an extra leaf, and the target is lifted to the union of its vertex paths. Project the lifted path, stop at its first vertex of $A$, and erase loops. A connection from the projected vertex set to $U$ implies a connection from the original lifted path to the lifted target. Split the conditional average by membership in $\mathcal G$. This proves \eqref{pathcmp}, including when some bond probabilities are zero or one.

Let $r$ tend to infinity, and suppose $w$ is comparable to a small fixed fraction of $r$ and, uniformly in $2r\le h\le 8r$,
\begin{equation}\label{armsflat}
 \pi_w(h)=(1+o(1))\pi(r).
\end{equation}
For a finite deterministic sample $\mathcal X$ with positive weights $\mu_x$ summing to one, let $W_x$ be the truncated arm event of length $h$ from $x$, and put $Y=\sum_x\mu_x 1_{W_x}$. Our samples will satisfy
\begin{equation}\label{var}
 \Var_w Y=o(\pi(r)^2).
\end{equation}

For $1\le s\le h$ and $D=\|x-y\|\ge4s$, define
\[
 E_s(x,y)=\beta_c \sum_{\substack{\|u-x\|<s\\\|v-y\|<s}}
       \tau(u-x)\tau(v-y)J(v-u).
\]
We have
\begin{align}
 \Pp_w(W_x\cap W_y)&\le\pi_w(s)^2+E_s(x,y),\label{joint}\\
 \tau(y-x)&\le\pi(s)^2+E_s(x,y),\label{full}\\
 E_s(x,y)&\le\beta_c T(D/3)\sum_{\|z\|<s}\tau(z)^2.\label{cs}
\end{align}
Expose the internal clusters of $x,y$ in the disjoint open balls of radius $s$. Conditional on these clusters, the two exit tests share only unexposed bonds between the two clusters. The difference between the conditional probability of both failures and the product of their probabilities is at most the probability that a shared bond is open: if $q$ is the conditional probability that all shared bonds are closed and $a,b$ are the probabilities of failure of the two exclusive tests, this difference is $ab(q-q^2)$. The two conditional marginal exit probabilities are functions of the respective internal clusters alone, which are independent. Averaging and using $1-e^{-\beta_c J}\le\beta_c J$ proves the joint bound. The same argument for the full model gives the product $\pi(s)^2$; full connection implies both exits. For \eqref{cs}, at each fixed displacement $v-u$ use Cauchy--Schwarz and $\|v-u\|>D/3$.

Prescribe for each sample point one thick quarter-face with a distinguished signed coordinate displacement in $[h,h+w]$ and each other signed displacement in $[0,h+w]$. Let $D_0$ say that no sample point reaches its prescribed face within $\Lambda_{h+w}(x)$. We show $\Pp_w(D_0)=o(1)$ under \eqref{armsflat}--\eqref{var}. For decreasing $D'$ write $\Delta_x(D')=\Pp_w(D')-\Pp_w(D'\mid W_x)$; positive association gives nonnegativity, and inclusion--exclusion gives subadditivity on intersections. Intersect the $N_d=d\,2^d$ images of $D_0$ under signed coordinate permutations about $x$ taking its prescribed piece through all pieces of the boundary. This intersection is disjoint from $W_x$: the first exit has overshoot at most $w$. By invariance and positive association,
\[
 \Pp_w(D_0)^{N_d}\le N_d\Delta_x(D_0).
\]
Average with $\mu_x$ to obtain
\begin{equation}\label{faces}
 \Pp_w(D_0)^{N_d}
 \le \frac{-N_d\Cov_w(1_{D_0},Y)}{\Ee_wY}=o(1).
\end{equation}

\section{Block comparison and subcritical exploration}
Set $R=\lfloor r/[100(d+10)]\rfloor$, $B=128$, $n_0=B^{\lfloor\log_B(R/10)\rfloor}$ and $w=\lfloor n_0/8\rfloor$. Tile a slab in the first two coordinates by disjoint cubes $Q_v=\Lambda_{10r}(c_v)$, with $c_v=(20r+1)(v_1,v_2,0,\ldots,0)$, $v\in\Z^2$. Let $B_v=\Lambda_{4r}(c_v)$. For adjacent cubes with union $\Pi$, assume that outside an event of probability $o(1)$ in the internal truncated bonds of $\Pi$, every open simple path in $\Pi$ of diameter at least $R/2$ admits a sample satisfying \eqref{var} uniformly. Assume also a sample satisfying \eqref{var} can be placed on an axis-parallel segment of length $R$.

Translate and rotate so the two centers are $0$ and $(20r+1)e_1$. On a finite graph where all lattice bonds have length at most $w$, assume internal bonds of $\Pi$ have their fresh truncated law and other bonds have arbitrary independent probabilities. Permit a virtual source $o$ attached to vertices outside $\Pi$, or to a strip on one exterior face of $Q_v$ other than its interface with $Q_{v'}$. A strip consists of layers with signed coordinate $10r-w,\ldots,10r$ relative to its center. Uniformly in these choices,
\begin{equation}\label{block}
 \Pp(o\leftrightarrow B_v,\ o\no B_{v'})=o(1).
\end{equation}
Indeed, write $L_1=R+w+2$ and start with $K_0=B_v$. For $1\le i\le d$, put $K_i$ at zero with half-widths $2r+iL_1$ in the first $i$ coordinates and $4r+iL_1$ in the rest. Then for $1\le m\le10$ put $K_{d+m}$ at $u_me_1$ with half-width $2r+(d+m)L_1$ in every coordinate, where $u_m=2rm$ for $m\le9$ and $u_{10}=20r+1$. The last box is inside $B_{v'}$. From any $z$ within distance $R$ of $K_{i-1}$ choose a thick quarter-face contained in $K_i$ with its containing cube in $\Pi$. For a shrinking step take $h=2r$, move inward in each coordinate and distinguish coordinate $i$; its new absolute value is at most $\max(|z_i|-2r,2r+w)$, and the other absolute values at most $\max(|z_j|,2r+w)$. For a translating step take $h=u_m-u_{m-1}$, move forward in the first coordinate and inward in the rest. Relative to the translated center, the first-coordinate error increases by at most $w$ and the other absolute values are at most $\max(|z_j|,2r+1+w)$. Since $(d+10)L_1\le r$ for large $r$, the required containing cubes stay inside $\Pi$.

For an open simple path from $o$ to $K_{i-1}$, the first lattice vertex is at distance greater than $R$ from $K_{i-1}$. The portion after the last vertex outside its $R$-neighborhood has diameter at least $R-w$ and is inside $\Pi$. Use \eqref{pathcmp} with target $K_i$, excluding a path only when this portion has no suitable sample. The exceptional probability is $o(1)$ by the path sample hypothesis. For each fixed path in the other class, \eqref{faces} gives $o(1)$ miss probability in the unconditioned fresh internal law. Sum over the $d+10$ steps. Likewise, a core connects inside its own cube to any specified face strip with probability $1-o(1)$: set the sample's coordinate perpendicular to that face to $2r-w$ in the appropriate sign, vary one transverse coordinate along an axis-parallel segment of length $R$, and apply \eqref{faces} with $h=8r$ and the outward distinguished coordinate.

Choose $\zeta,\eta>0$ such that independent site percolation on $\Z^2$ at density $1-\zeta-4\eta/\zeta$ percolates. At one sufficiently large $r$, finite coupling makes the error in \eqref{block} less than $\eta$ and strip success probability greater than $1-\zeta$ at some common $0<\beta'<\beta_c$. The first transfer is uniform in the exterior law because only the internal bonds of two cubes change. Work now at $\beta'$ using only bonds of range $w$.

Mark index zero successful. Queue its four neighbors, each with a separate virtual source wired to its whole inward strip. A chain is a simple sequence of nonzero indices from its initial neighbor. Its graph contains the internal bonds of its cubes, bonds between consecutive cubes, and the initial source wiring. Maintain for each queued chain that its source-to-final-core event $H$ has conditional probability greater than $1-\zeta$ given all reveals. Process the queue in order, visiting each index at most once. Expose its final cube and the incoming interface if present. Let $\psi$ be the conditional probability after exposure of the extended event $H'$ for any given unvisited neighbor. Declare success when $H$ occurs and all such $\psi>1-\zeta$; then mark the new neighbors visited and queue their extended chains. The initial neighbors are marked visited at initialization. A queued chain has only its final cube and its incoming interface unexposed. In particular, immediately before a processing step the bonds of the final cube, neighbor cube, and their interface are fresh. If the virtual strip is in the pair, it is exterior since the neighbor toward zero is already visited. Applied conditionally to the extended graph, \eqref{block} gives $\Pp(H\setminus H')\le\eta$. Since $H$ is known after exposure, $\Pp(H,\psi\le 1-\zeta)\le\eta/\zeta$ by iterated expectation. Thus the failure probability given the preceding reveals is at most $\zeta+4\eta/\zeta$.

Use an independent uniform at each index to make the success decision with its conditional probability, and then draw the newly exposed bonds given that decision. This preserves the product law and couples the independent site cluster of zero (forced open) inside the successful indices. With positive probability infinitely many distinct cores connect to the finite union of initial strips. As each source-to-core path after removing its first virtual bond is an actual open path from a strip, an actual infinite cluster exists with positive probability. Countability and translation invariance then give $\theta(\beta')>0$, a contradiction. Therefore no sequence of scales can satisfy the two sample conditions and \eqref{armsflat}.

\section{A first bound by separating long-edge endpoints}
We show
\begin{equation}\label{slow}
 \pi(n)=O((\log\log n)^{-1}).
\end{equation}
Otherwise take $n\to\infty$ with $\pi(n)\log\log n\to\infty$, set $L=\log n$ and $N=\lfloor(\log L)/100\rfloor$. In $[L/3,2L/3]$ on the log-radius axis, choose disjoint subintervals of length $4\sqrt L$. The sum of drops of $\pi$ is at most one; for $r$ obtained by rounding the exponential of a suitable midpoint and $j=\lfloor r e^{-\sqrt L}\rfloor$, this gives
\begin{equation}\label{drop}
 \pi(j)-\pi(10r)=O(L^{-1/2}).
\end{equation}
In particular $N\pi(r)\to\infty$. Truncation changes the arm probability to $j$ by at most $Cj^dT(w)$, by testing all discarded bonds incident to the inner box. Closing all discarded bonds incident to $\Lambda_{8r}$ has probability at least $\exp[-Cr^dT(w)]=\exp[-o(\log L)]$ and is independent of the retained bonds. On it both full arm tests at $j$ and $8r$ agree with their truncated versions. Therefore $\pi_w(j)-\pi_w(8r)\le L^{-1/2+o(1)}$ by \eqref{drop}. All the additive errors are $o(1/N)$, proving \eqref{armsflat}.

Set $\delta_0=N^{-5}$, $\delta_{a+1}=\delta_a^3$ for $0\le a\le N$, and $\delta=\delta_{N+1}$. Then $\log(1/\delta)=5\cdot3^{N+1}\log N=o(\sqrt L)$. Any $N$ points mutually separated by at least $\delta r$, equally weighted, satisfy \eqref{var}. Indeed, take $s=j$ in \eqref{joint}--\eqref{cs}: the correction is uniformly
\[
 C j^d T(\delta r/3)\le C(\log L)(e^{-\sqrt L}/\delta)^d=o(\pi(r)^2).
\]
The product term is bounded by $(1+o(1))\pi(r)^2$ by \eqref{drop}, and the diagonal contribution is at most $\pi_w(h)/N=o(\pi(r)^2)$. Such points fit on the required line segment.

For a fixed pair of cubes $\Pi$, at each $0\le a\le N$ exclude two distinct open internal bonds longer than $\delta_a r$ with endpoints within $5N\delta_{a+1}r$ of each other. The union of excluded events has probability at most
\[
 C\sum_{a=0}^N r^d(N\delta_{a+1} r)^d T(\delta_a r)^2
 \le C (N+1)(\log L)^2 (N\delta_0)^d=o(1).
\]
This follows by summing over the first endpoint and its nearby endpoint and then the other ends; distinct bonds are independent even if they share a vertex. The distance thresholds all diverge, and \eqref{tail} controls all tail factors.

Outside these events, suppose a simple path of diameter at least $R/2$ lacks the sample. Choose a maximal $\delta r$-separated set of representatives of size less than $N$ and assign every vertex to a representative within $\delta r$. Join representatives by original path transitions. Between the representatives of a diametral pair, take a simple representative path, selecting one original bond per transition. There are fewer than $N$ distinct selected bonds, with successive gaps at most $2\delta r$. Some $a\in\{0,\ldots,N\}$ has no selected length in $(\delta_{a+1} r,\delta_a r]$. At least two selected lengths exceed $\delta_a r$, for otherwise the total displacement is at most $w+N\delta_{a+1} r+2N\delta r<R/2-2\delta r$. Consecutive such long bonds in their induced order give excluded endpoints at distance at most $5N\delta_{a+1}r$. Thus every path admits a sample, contradicting the block exploration and establishing \eqref{slow}.

\section{Susceptibility and flat scales}
First, $\chi(n)=O(n^d/\log\log n)$: partition the sum at radius $\sqrt n$, and use \eqref{slow} on the outer terms. For large dyadic $n$, apply \eqref{full} with $s=n/8$ and sum over $n/2<\|x\|\le n$ for the pair $(0,x)$. In the correction, for every fixed $u$ and $v-x$, the sum in $x$ of $J(v-u)$ is at most $T(n/5)$, since $\|v-u\|>n/4$. Consequently
\begin{align*}
 \chi(n)&\le\chi(n/2)+C n^d\pi(n/8)^2+\beta_c T(n/5)\chi(n/8)^2 .
\end{align*}
By \eqref{tail} and the preliminary bound on $\chi$, the last term is $o(1)\chi(n/8)$. Thus
\begin{equation}\label{recur}
 \chi(n)\le 2\chi(n/2)+C n^d\pi(n/8)^2 .
\end{equation}

If no polynomial upper bound holds, take dyadic scales with $f_J=-\log_2\pi(2^J)=o(J)$. For $f_i=-\log_2\pi(2^i)$, there exist $m\in[J/3,2J/3]$ and $\varepsilon_J\to0$ such that $|f_i-f_m|\le\varepsilon_J |i-m|$ for $0\le i\le J$. To see this, greedily take disjoint integer intervals of slope greater than $\varepsilon_J$ in decreasing length. Every bad interval lies in a triple enlargement of a selected interval. These triples cover at most $4(f_J-f_0)/\varepsilon_J$ integers, which is less than $J/3-1$ for a suitable $\varepsilon_J$. Take $r=2^m$ and use monotonicity between dyadic scales. For any fixed small $a>0$, as $r$ runs along this sequence,
\begin{equation}\label{flat}
 \frac{\pi(cr)}{\pi(r)}\longrightarrow 1\quad(c>0\text{ fixed}),\qquad
 \pi(j)\le 2(r/j)^a\pi(r)\quad (1\le j\le r).
\end{equation}
Arguments are rounded when needed. Choose $2a<\min(d-1,\log_B2)$. Iterating \eqref{recur} gives, for $1\le j\le16r$,
\begin{equation}\label{chiFlat}
 \chi(j)\le C j^d(r/j)^{2a}\pi(r)^2.
\end{equation}
At each dyadic halving the relative factor is $2^{1-d+2a}<1$; bounded initial scales are covered since $r^a\pi(r)\ge\pi(1)/2$ by \eqref{flat}. Fixed multiples beyond $r$ and dyadic rounding change only the constant.

In losing a full arm of length $h\le8r$ on truncation, a first discarded bond has an endpoint in $\Lambda_{8r}$ accessible by a retained path. Independence and a union bound cost at most
\[
 \beta_c T(w)\chi(8r)\le C r^d T(w)\pi(r)^2=o(\pi(r))
\]
by \eqref{tail}, \eqref{slow} and \eqref{chiFlat}. Thus \eqref{armsflat} holds. For $s$ a fixed positive fraction of $r$, with $s\le r$ and $D\ge4s$, the error in \eqref{cs} is $o(\pi(r)^2)$ uniformly, using
\begin{equation}\label{tauSq}
 \sum_{\|z\|<s}\tau(z)^2\le C s^{d/2}+\pi(\lfloor\sqrt s\rfloor)\chi(s).
\end{equation}
Here the first contribution times the tail is $O((\log\log s)s^{-d/2})$, which is $o(\pi(r)^2)$ since $2a<d/2$ and $r^a\pi(r)\ge\pi(1)/2$. The second contribution times the tail is $o(\pi(r)^2)$ by \eqref{slow} and \eqref{chiFlat}. For smaller distances put $s=\lfloor D/5\rfloor$. Uniformly for any fixed $c_0>0$ and $c_0\sqrt r\le D\le5r$,
\begin{equation}\label{pair}
 \Pp_w(W_x\cap W_y)\le C(r/D)^{2a}\pi(r)^2 .
\end{equation}
In fact the first contribution in \eqref{tauSq} times $T(D/3)$ is $O(s^{-2a})$, bounded by the right side as $r^a\pi(r)\ge\pi(1)/2$. For the second use $s^d T(D/3)\pi(\lfloor\sqrt s\rfloor)=o(1)$ uniformly in the stated range and \eqref{chiFlat}. The product in \eqref{joint} satisfies the same upper bound by \eqref{flat}. For distances beyond $5r$ in the bounded block geometry the fixed-fraction estimate suffices.

\section{Binary-tree samples and uniformly good crossings}
Let $n_j=n_0 B^{-j}$, and let $H$ be the last index with $n_H\ge\sqrt r$. Consider $2^H$ equally weighted points indexed by the leaves of a full binary tree. Require leaves splitting at depth $j$ to have distance at least $n_j/10$. On an axis-parallel line segment of length $R$, construct this by adding either zero or $\lfloor n_j/3\rfloor$ at each level. Two independent leaf labels split at depth $j$ with probability $2^{-j-1}$. For each fixed $j$, use $s=\lfloor n_j/50\rfloor$ in \eqref{joint} and the fixed-fraction estimate for the correction; the pair probability is bounded by $(1+o(1))\pi(r)^2$. For arbitrary $j$, \eqref{pair} with $c_0=1/10$ or the fixed-fraction bound gives $C B^{2aj}\pi(r)^2$. This is summable against $2^{-j-1}$. Equal labels contribute $2^{-H}\pi_w(h)=o(\pi(r)^2)$, since $2^{-H}=O(r^{-(\log_B2)/2})$ and $a<(\log_B2)/2$. Dominated convergence and \eqref{armsflat} prove \eqref{var} uniformly for these samples.

We build one on every crossing except on an event of probability $o(1)$. At scale $n=n_j$, use grid centers $c\in n\Z^d$ and boxes $\Lambda_{3n}(c)\cap\Pi$. Call a box directly bad if it contains an open bond of length greater than $n/(4B)$ with an endpoint that has an arm of length at least $n/4$ inside the box after removing the bond. Its probability is at most
\[
 C n^d T(n/(4B))\pi(\lfloor n/4\rfloor)=o(1)
\]
uniformly at these scales by independence, \eqref{tail}, and \eqref{slow}. Declare final-level boxes good. An earlier box is bad if it is directly bad or if it contains two disjoint bad children at scale $n/B$. Containment and disjointness are tested with the uncut cubes. There are only a bounded number of possible children; disjoint children are independent because badness uses only internal bonds in the cut boxes. If $b_j$ is the largest probability of badness and $e_r=o(1)$ bounds direct badness, then $b_j\le e_r+C b_{j+1}^2$ and $b_H=0$. Thus $b_j\le2e_r$ for large $r$. Only boundedly many root boxes meet $\Pi$, so all are good with probability $1-o(1)$.

In a good box of scale $n$, take a simple open path starting within $n$ of the center, stopped at first reaching distance at least $n$ from its start, with steps at most $n/4$. It stays in the uncut cube and is assumed to stay in $\Pi$. At a nonfinal level all its steps are at most $n/(4B)$: otherwise, removing such a step leaves one of the two portions with endpoint displacement at least $3n/8$ by the triangle inequality, making the parent directly bad. Write $m=n/B$. Take the first points at distances at least $n/4,n/2,3n/4$ from the start and follow their paths until reaching distance $m$ from each of these points. This is possible by the remaining displacement. The starting points overshoot by at most $m/4$. Center children at their nearest grid points of $m\Z^d$. Each path stays inside its child; all three uncut children lie inside the uncut parent. The child centers have pairwise distance at least $n/4-m/4-m$, and subtracting $6m$ shows the cubes are pairwise separated by more than $n/10$. At least two children are good. Iterate on those two using the inherited step bound $m/4$; at a final level select the starting vertex. The points have the required separations for the tree sample.

A simple crossing of diameter at least $R/2$ supplies the initial path from a diametral vertex stopped on first reaching $n_0$, because $n_0\le R/10$ and $w\le n_0/8$. Its nearest root center is within $n_0$. This yields the simultaneous path sample condition. The block contradiction now rules out the failure of polynomial decay.

\section{Consequences}
Decrease the power if needed to obtain $0<\alpha<1/4$. Substitute the upper bound for $\pi$ into \eqref{recur} and sum the dyadic recurrence to get $\chi(n)\le Cn^{d-2\alpha}$, because $2^{1-d+2\alpha}<1$. Couple the model at $\beta_c+h$ to the critical one by independent extra bonds of probabilities $1-\exp[-hJ(z)]$. Either the critical cluster reaches distance $n$, or an added bond touches the critical cluster inside $\Lambda_n$ before any new connection can extend to infinity. Hence
\[
 \theta(\beta_c+h)\le \pi(n)+h\|J\|_1\chi(n).
\]
Taking $n=\lceil h^{-1/(d-\alpha)}\rceil$ finishes the proof of Theorem~\ref{thm}.

\noindent AI tools used: ChatGPT

\begin{thebibliography}{9}
\bibitem{Feng} Y. Feng, \emph{Polynomial decay of the one-arm probability for critical percolation in dimensions three and higher}, arXiv:2612.24674v2, 2026. \url{https://arxiv.org/abs/2612.24674v2}.
\bibitem{Pei} Y. R. Pei, \emph{No infinite cluster at criticality for long-range percolation with fast-decaying interactions}, website edition, December 2026. \url{https://peabrane.github.io/files/pei-2026-long-range-percolation.pdf}.
\end{thebibliography}
\end{document}